\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,url}
\usepackage{xcolor}
\usepackage[expansion=false]{microtype}
\ifdefined
\fi
\newcommand{\R}{\mathbb{R}}
\newcommand{\Sn}{S^n}
\newcommand{\SO}{\mathrm{SO}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\title[The weak Knaster conjecture]{A counterexample to\\ the weak Knaster conjecture}
\author[X. Li]{Xiangyu Li}
\address{Department of Mathematics, University of Toronto, 40 St.\ George Street,
Toronto, ON M5S 2E4, Canada}
\email{xiangyuu.li@mail.utoronto.ca}

\begin{document}
\begin{abstract}
The weak Knaster conjecture asks whether, for fixed \(\ell,d\) and sufficiently
large \(n\), every \(\ell\)-point subset of \(S^n\) can be rotated into a fibre
of every continuous map \(S^n\to\mathbb{R}^d\). We disprove the conjecture
for \((\ell,d)=(4,1)\) and \((3,2)\). Together with the theorems of Hopf and
Floyd, this settles the conjecture for all \(\ell\) and \(d\). In each dimension
we construct a real analytic map to the plane that is nonconstant on every
triple of distinct points on a sufficiently short great-circle arc. Its first
coordinate is nonconstant on the four points obtained by adjoining the
antipode of any point of the triple.
\end{abstract}
\maketitle

\section{Disclaimer}
{\color{red} Except for this disclaimer, this paper is completely written by ChatGPT-6.3 Astra with guidance from the author. The author expects to completely re-write this result in a more human digestible way and upload it to arXiv during the coming weeks.}

\section{Introduction}

Let \(\Sn\) be the unit sphere in \(\R^{n+1}\). Given an \(\ell\)-point set
\(X\subset\Sn\) and a continuous map \(F:\Sn\to\R^d\), can one find a rotation
\(\sigma\in\SO(n+1)\) such that \(F\) is constant on \(\sigma X\)?
Knaster~\cite{Kn} asked this question for \(n=d+\ell-2\). Even in the
scalar case \(d=1\), Kashin and Szarek~\cite{KS} gave counterexamples for
all sufficiently large \(\ell\). Hinrichs and Richter~\cite{HR} gave further
counterexamples in smaller dimensions.

What if we allow the dimension of the sphere to be arbitrarily large?
The \emph{weak Knaster conjecture} of Bukh and Karasev~\cite[Conjecture~1.1]{BK}
asserts that some \(n=n(\ell,d)\) suffices for all \(X\) and \(F\).
For \(d=1\) this possibility was raised by Kashin and Szarek~\cite[p.~934]{KS}
and conjectured by Dol'nikov and Karasev~\cite[Conjecture~2]{DK}.
We determine exactly when such a rotation is guaranteed.

\begin{theorem}\label{thm:classification}
Let \(n,d\ge 1\) and \(\ell\ge 2\). Every \(\ell\)-point subset of \(\Sn\)
can be rotated into a fibre of every continuous map \(\Sn\to\R^d\) if and
only if one of the following holds.
\begin{enumerate}
\item \(\ell=2\) and \(n\ge d\).
\item \(\ell=3\), \(d=1\) and \(n\ge2\).
\end{enumerate}
\end{theorem}

Hopf~\cite{H} and Floyd~\cite{F} proved the two positive cases
on \(S^d\) and \(S^2\), respectively. These suffice since we may
restrict the map to a great sphere of the appropriate dimension containing
the given points and extend a rotation by the identity on the orthogonal
complement.

If \(n<d\), the inclusion \(\Sn\hookrightarrow\R^d\) is injective.
On \(S^1\) the first coordinate has fibres of size at most two. The remaining
cases reduce to constructing counterexamples in every dimension for
\((\ell,d)=(4,1)\) and \((3,2)\), the two cases singled out in~\cite{BK}.
Indeed, we may always add points to a counterexample or append zero
coordinates to the map.

For an orthonormal pair \(p,v\in\R^{n+1}\), let \(\gamma_{p,v}(t)=p\cos t+v\sin t\).

\begin{proposition}\label{prop:local}
For every \(n\ge1\) there exist real analytic functions \(F,g:\Sn\to\R\)
and a number \(0<\delta<\pi\) with the following property. For each \(p\in\Sn\)
there is a real number \(a_p\) such that
\[
  t\longmapsto (F+a_p g)(\gamma_{p,v}(t))
\]
is strictly convex on \((-\delta,\delta)\) for every unit vector \(v\perp p\).
Moreover, \(a_p=0\) whenever \(F(p)=F(-p)\).
\end{proposition}

To finish the proof of Theorem~\ref{thm:classification}, take any three distinct
points on a great-circle
arc of length less than \(\delta\) and call one of them \(p\). On this arc
\(F+a_p g\) is strictly convex, so it takes each value at most twice.
Hence \((F,g)\) cannot be constant on the three points. If we adjoin \(-p\), then
\(F\) alone cannot
be constant on the resulting four points, since equality at \(p,-p\) would
force \(a_p=0\). Both arguments apply after any rotation.

\section{Proof of Proposition~\ref{prop:local}}

Karasev~\cite[\S\S2--3]{K} used three nearby points on a great circle and the
antipode of the middle point to disprove a conjecture of Makeev on \(S^2\).
We adopt his idea of prescribing where a function agrees with its antipodal
reflection by choosing its odd part.

For a function \(u\) on \(\Sn\) and a unit-speed great circle \(\gamma\),
write \(u'\) and \(u''\) for the derivatives of \(u\circ\gamma\) at zero,
and \(u\) for \(u(\gamma(0))\) in expressions involving these derivatives.
At a maximum a smooth function has \(u''\le0\) in every direction.
We can, however, make a linear combination of two second derivatives
positive everywhere by allowing one coefficient to depend on the base point.

\begin{lemma}\label{lem:positive}
For every \(n\ge1\) there are real analytic functions \(f,g,h:\Sn\to\R\),
with \(f\) even and \(g,h\) odd, such that along every unit-speed great circle
\begin{equation}\label{eq:key}
  f''+hg''>\tfrac12.
\end{equation}
\end{lemma}

\begin{proof}[Proof of Proposition~\ref{prop:local} from Lemma~\ref{lem:positive}]
Set \(F=f+\tau h\), where \(\tau>0\) is small enough that
\(\tau|h''|<1/4\) on every unit-speed great circle. Take \(a_p=h(p)\).
Since \(f\) is even and \(h\) is odd, \(F(p)-F(-p)=2\tau h(p)\).

For \(u_p=F+h(p)g\) and \(\gamma=\gamma_{p,v}\), we have
\[
  (u_p\circ\gamma)''(0)=f''+h(p)g''+\tau h''>\tfrac14.
\]
We hold \(h(p)\) fixed when differentiating. Since
\((u_p\circ\gamma)''(t)\) is continuous in \(p,v,t\) and the set of
orthonormal pairs is compact, it stays positive for \(|t|<\delta\)
with some \(\delta\in(0,\pi)\) independent of \(p,v\).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:positive}]
We start with \(f=g=h=0\). Along \(\gamma_{p,v}\) we want to make
\(Q=f''+hg''\) close to \(1=\sum_j v_j^2\), uniformly in \(p,v\).
We add one summand at a time.

To produce \(v_j^2\) we use a rapidly oscillating sine function
\[
  w(x)=\varepsilon^2\sin(x_j/\varepsilon^2),\qquad \varepsilon>0.
\]
Writing \(\theta=p_j/\varepsilon^2\), we have \(w'=v_j\cos\theta\) and
\(w''=-\varepsilon^{-2}v_j^2\sin\theta-p_j\cos\theta\). Thus
\begin{equation}\label{eq:wave}
  (w^2/2)''-2ww''=(w')^2-ww''=v_j^2+p_jw\cos\theta.
\end{equation}
The last term has absolute value at most \(\varepsilon^2\).

We can supply \((w^2/2)''\) by adding \(w^2/2\) to \(f\). To produce
\(-2ww''\), we add \(\varepsilon w\) to \(g\) and \(-2w/\varepsilon\)
to \(h\). This creates a potentially large term \(\varepsilon hw''\).
Subtracting \(\varepsilon hw\) from \(f\) cancels it. Thus we set
\[
  \widetilde f=f+\tfrac12w^2-\varepsilon hw,\qquad
  \widetilde g=g+\varepsilon w,\qquad
  \widetilde h=h-2w/\varepsilon.
\]
These changes preserve the required parities since \(w\) is odd, and all
three functions remain real analytic. Writing
\(\widetilde Q=\widetilde f''+\widetilde h\,\widetilde g''\), we obtain by
the product rule
\begin{equation}\label{eq:increment}
  \widetilde Q-Q
  =(w^2/2)''-2ww''-\varepsilon(2h'w'+h''w)-2wg''/\varepsilon.
\end{equation}
The last two terms tend uniformly to zero as \(\varepsilon\to0\), since
\(|w|\le\varepsilon^2\), \(|w'|\le1\) and the derivatives of \(g,h\) are bounded
independently of the new \(\varepsilon\). Thus \(\widetilde Q-Q\) tends uniformly
to \(v_j^2\).

For \(j=1,\ldots,n+1\), choose \(\varepsilon\) at step \(j\) so that the
increment differs from \(v_j^2\) by less than \(1/(2(n+1))\).
Summing the increments proves~\eqref{eq:key}.
\end{proof}

\section{Simultaneous equalities}

Bukh~\cite[Problem~5]{B} asks whether, for fixed \(r\) and sufficiently large
\(n\), any \(r\) pairs \(x_i,y_i\in\Sn\) and continuous functions
\(f_i:\Sn\to\R\) admit a common rotation \(\sigma\) such that
\[
   f_i(\sigma x_i)=f_i(\sigma y_i)\qquad (1\le i\le r).
\]
He records positive answers for \(r=1,2\). For \(r=3\) the answer is
negative even when the six endpoints are distinct and the three functions
are identical.

Take \(F\) and \(\delta\) from Proposition~\ref{prop:local}. Fix a great circle
\(\gamma=\gamma_{p,v}\) and choose \(s\in(0,\delta/4)\). Use \(F\) for the pairs
\[
  (p,-p),\qquad \bigl(\gamma(s),\gamma(2s)\bigr),\qquad
  \bigl(\gamma(3s),\gamma(4s)\bigr).
\]
If a rotation \(\sigma\) gives equality on the first pair, then
\(a_{\sigma p}=0\). Hence \(F\circ\sigma\circ\gamma\) is strictly convex
on \([0,4s]\). Its secant slope on \([s,2s]\) is therefore strictly smaller
than on \([3s,4s]\), so the two slopes cannot both vanish. Adding pairs
gives counterexamples for all \(r\ge3\).

\section{A dimension bound for three consecutive vertices}\label{sec:quant}

The weak Knaster conjecture calls for one dimension that works for all
configurations of a given size. The distinction between a fixed configuration
and a uniform bound already arises for three vertices of a regular polygon.

For an odd prime \(q\), let \(N(q)\) be the least positive integer \(n\)
such that every continuous map \(\Sn\to\R^2\) is constant on some rotated
copy of three consecutive vertices of a regular \(q\)-gon inscribed in a
great circle. Since the whole polygon is an orbit of the cyclic group of
order \(q\) acting on \(S^1\), Bukh and Karasev~\cite[Theorem~1.2]{BK}
give \(N(q)\le 2q-1\). Their theorem gives an isometric copy in \(S^{2q-1}\).
The induced isometry of the two-dimensional spans extends to a rotation of
\(\R^{2q}\).

\begin{proposition}\label{prop:quant}
In Proposition~\ref{prop:local} one can take \(\delta=100^{-2n-3}\).
Consequently \(N(q)\ge c\log q\) for some absolute \(c>0\) and every
odd prime \(q\).
\end{proposition}

\begin{proof}
Put \(m=n+1\) and use \(\varepsilon_j=100^{-j}\) at step \(j\) in the proof
of Lemma~\ref{lem:positive}. Denote the corresponding function \(w\) by \(w_j\) and set
\(E=\sum_{j=1}^m\varepsilon_j^2<1/100\). The formulas for \(w'\) and \(w''\) give
\begin{equation}\label{eq:sums}
  \sum_j |w_j'|^2\le 1,\qquad
  \sum_j \varepsilon_j^2|w_j''|\le 1+E.
\end{equation}
By~\eqref{eq:wave} the terms involving a single coordinate sum to within
\(E\) of \(1\). For the mixed terms at step \(j\), substitute
\(h=-2\sum_{i<j} w_i/\varepsilon_i\) and
\(g=\sum_{i<j}\varepsilon_i w_i\) in~\eqref{eq:increment}. For \(i<j\) the
resulting term is
\[
  R_{ij}=4\rho w_i'w_j'+2(\rho-\rho^{-1})w_i''w_j,\qquad
  \rho=\varepsilon_j/\varepsilon_i.
\]
Since \(|w_j|\le\varepsilon_j^2\), we have
\[
  |R_{ij}|\le 100^{-(j-i)}
  \bigl(4|w_i'w_j'|+2\varepsilon_i^2|w_i''|\bigr).
\]
For each \(k\ge1\), summing over \(j-i=k\) and using Cauchy--Schwarz
and~\eqref{eq:sums} gives
\[
  \sum_{j-i=k}|R_{ij}|\le 100^{-k}(6+2E).
\]
Thus \(|f''+hg''-1|\le E+(6+2E)/99<1/2\), as required.

Write \(\eta=\varepsilon_m\). Since \(\sum_j\varepsilon_j^{-1}<2/\eta\),
we obtain from~\eqref{eq:sums} and the formulas for \(g,h\) that
\[
  |h'|\le 4/\eta,\qquad |g''|\le 2/\eta,\qquad |h''|\le 4/\eta^3.
\]
Take \(\tau=\eta^3/100\) and \(\delta=\eta^2/100\). Along any
\(\gamma=\gamma_{p,v}\), the coefficient \(h(p)\) differs from
\(h(\gamma(t))\) by at most \(4|t|/\eta\). Applying~\eqref{eq:key} at
\(\gamma(t)\) gives, for \(|t|<\delta\),
\[
  (u_p\circ\gamma)''(t)>
  \tfrac12-4\tau/\eta^3-8|t|/\eta^2>0.
\]
Finally, the three vertices lie on an arc of length \(4\pi/q\). For
\(n=N(q)\) we must therefore have \(4\pi/q\ge100^{-2n-3}\), since
otherwise \((F,g)\) would contradict the definition of \(N(q)\).
Taking logarithms gives the lower bound.
\end{proof}


\begin{thebibliography}{9}
\raggedright
\bibitem{B}
B.~Bukh, \emph{Interesting problems}, Problem~5 (accessed 27 December 2026),
\mbox{\url{https://www.borisbukh.org/problems.html}}.
\bibitem{BK}
B.~Bukh and R.~Karasev, \emph{Suborbits in Knaster's problem},
Bull. Lond. Math. Soc. \textbf{46} (2014), 269--278.
\bibitem{DK}
V.~L.~Dol'nikov and R.~N.~Karasev, \emph{Dvoretzky type theorems for
multivariate polynomials and sections of convex bodies},
Geom. Funct. Anal. \textbf{21} (2011), 301--318.
\bibitem{F}
E.~E.~Floyd, \emph{Real-valued mappings of spheres},
Proc. Amer. Math. Soc. \textbf{6} (1955), \mbox{957--959}.
\bibitem{HR}
A.~Hinrichs and C.~Richter, \emph{The Knaster problem: More counterexamples},
Israel J. Math. \textbf{145} (2005), 311--324.
\bibitem{H}
H.~Hopf, \emph{Eine Verallgemeinerung bekannter Abbildungs- und
\"Uberdeckungss\"atze}, \mbox{Portugal. Math.} \textbf{4} (1944), 129--139.
\bibitem{K}
R.~N.~Karasev, \emph{A note on Makeev's conjectures},
J. Math. Sci. \textbf{212} (2016), 521--526.
\bibitem{KS}
B.~S.~Kashin and S.~J.~Szarek, \emph{The Knaster problem and the geometry of
high-dimensional cubes}, C. R. Math. Acad. Sci. Paris \textbf{336} (2003), 931--936.
\bibitem{Kn}
B.~Knaster, \emph{Probl\`eme 4}, Colloq. Math. \textbf{1} (1947), 30--31.
\end{thebibliography}
\end{document}